\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,letterpaper]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{xcolor}
\usepackage[colorlinks,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}

\newcommand{\D}{\mathcal D}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\st}{\operatorname{st}}
\newcommand{\PD}{\mathrm{PD}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem*{main}{Theorem A}
\newtheorem*{formula}{Theorem B}
\newtheorem{prop}{Proposition}[section]
\newtheorem{lem}[prop]{Lemma}
\theoremstyle{remark}
\newtheorem{rem}[prop]{Remark}
\title{A counterexample to Kielak's virtual fibering conjecture\\ for aspherical manifolds}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct a closed orientable smooth aspherical $7$-manifold whose
fundamental group $G$ is RFRS and has vanishing $L^2$-Betti numbers
in every degree over every field. No epimorphism from a finite-index
subgroup of $G$ onto $\mathbb{Z}$ has finitely presented kernel. In
particular, no finite cover fibers over the circle. This disproves Conjecture~4.6 of Kielak. We use a Davis manifold
whose universal cover fails to be simply connected at infinity. The key
step is a choice of flag triangulation for the Coxeter nerve. A calculation
with staircase products expresses the skew-field homology of $G$
in terms of the reduced homology of a punctured homology sphere.
\end{abstract}

\section{Introduction}

Can homology detect virtual fibering over the circle? For closed aspherical
manifolds with residually finite rationally solvable (RFRS) fundamental
group $G$, Kielak \cite[Conjecture~4.6]{K} proposed that a finite cover
fibers over the circle if and only if
\begin{equation}\label{eq:van}
   \beta_i^{(2)}(G;k)=0 \qquad \text{for every field $k$ and all $i\geq 0$.}
\end{equation}
This invariant is the dimension of $H_i(G;\D_{kG})$ over the
Hughes-free division ring $\D_{kG}$ of $kG$, as in
\cite[Definition~2.11]{FIK}. For $k=\Q$ it is the ordinary $L^2$-Betti
number. We disprove the sufficiency of \eqref{eq:van}.

\begin{main}
There is a closed connected orientable smooth aspherical $7$-manifold $M$
whose fundamental group $G$ is RFRS and satisfies \eqref{eq:van}.
For every subgroup $H\leq G$ of finite index and every epimorphism
$\chi\colon H\to\Z$, the kernel of $\chi$ is not finitely presented.
In particular, $M$ does not virtually fiber over the circle.
\end{main}

The group $G$ in Theorem~A is an orientable
$\PD^7$-group over $\Z$. By Fisher, Italiano and Kielak
\cite[Theorem~B]{FIK}, there is a \emph{single} such epimorphism whose
kernel is an orientable $\PD^6$-group over every field simultaneously.
Thus all these duality properties can hold for one kernel even when
finite presentation fails for every choice of cover and character.
The separate question of integral Poincar\'e duality for a virtual
kernel \cite[Conjecture~4.3]{K} remains outside this argument.

\paragraph{Related examples.}
Hughes, Leary and L\"uck \cite[Theorem~5.5]{HLL} constructed closed
aspherical manifolds in every dimension at least three with vanishing
over all fields and no virtual fibering. In dimension seven they take a
circle bundle over a product of three surfaces. The fiber is invisible
to rational characters even in finite covers, and the group fails to be
virtually RFRS \cite[Remark~5.3]{HLL}. Their other construction
\cite[Theorem~3.1]{HLL} permits RFRS groups, including $\Z$, on
nonaspherical manifolds. Hughes and L\"uck \cite[\S6.a]{HL} revisit
the aspherical bundle examples using twisted $L^2$-torsion.

Avramidi, Okun and Schreve \cite{AOS1,AOS2} produced closed aspherical
$7$-manifolds that do not virtually fiber by finding positive homology
growth in odd characteristic. Their Theorem~C(2) in \cite{AOS2} gives
examples with word hyperbolic special fundamental group.
Our example has vanishing $L^2$-Betti numbers also in odd characteristic.
Its fundamental group contains $\Z^4$, so the question for real hyperbolic
manifolds is separate.

\paragraph{The construction.}
Davis \cite[\S10.5]{Davis} builds closed aspherical manifolds from
flag triangulations of homology spheres with nontrivial fundamental
group. Their universal covers fail to be simply connected at infinity.
This already obstructs every finitely presented virtual kernel, by
combining the one-endedness theorem of Fisher, Italiano and Kielak
with Jackson's theorem on extensions (Section~\ref{sec:ends}).

The problem is to choose the triangulation so that \eqref{eq:van}
holds. Two useful vanishing results illustrate the issue. For
barycentric subdivisions of generalized homology $6$-spheres,
\cite[Corollary~4.18 and Remark~4.19]{AOS3} leaves degrees three and
four to consider. For the manifold of Theorem~A the ordinary and mod-two
vanishings also follow from Choi's Theorem~1.1 \cite{Choi}, since $G$
embeds in a right-angled Artin group.
We give a uniform calculation that includes every odd prime.

We start with Newman's example \cite{Newman} in the form described
by Davis \cite[Example~10.3.2]{Davis}. The homology sphere is the
boundary of $B\times D^4$, where $B$ is a punctured
Poincar\'e homology $3$-sphere. Projection onto $B$ has a section,
so the boundary retains a nontrivial fundamental group. To compute homology, triangulate
the boundary of $D^4$ as a join of four pairs of vertices and use the staircase
triangulation over each simplex of $B$. The inequality $4>\dim B$
allows a sequence of vertex deletions in each product piece. Gluing
the pieces recovers the reduced homology of $B$, which vanishes.
The calculation works with any division ring containing the group
algebra. We state it next in a form that separates the roles of the
homology and the fundamental group of $B$.

\section{Staircase products and the homology formula}\label{sec:formula}

An ordered simplicial complex has a total order on its vertices.
We write $P\times Q$ for the \emph{staircase triangulation} of the
product. Its simplices are sets of vertex pairs forming a chain in the
coordinatewise order and projecting to simplices in both factors.
On each product of simplices this is the usual triangulation by monotone
paths. Indeed, merging the ordered partial sums of the two lists of
barycentric coordinates partitions the unit interval into subintervals
whose lengths are the weights along such a path. Ties give common
faces. This construction restricts to subcomplexes. It preserves the
flag property, since a clique is a chain and projects to cliques.
Recall that a complex is flag if every finite clique spans a simplex,
and a subcomplex is full if it contains every simplex on its vertices.

For $r\geq 1$ put
\[
 S_r=\{p_1^+,p_1^-\}*\cdots *\{p_r^+,p_r^-\},
 \qquad D_r=S_r*\{c\},
\]
where each pair is discrete and $*$ denotes simplicial join. These
triangulate the boundary of the $r$-dimensional cross-polytope and its
cone, respectively. Order the pairs consecutively as displayed and put
$c$ last. Let $B$ be a nonempty finite ordered flag complex, and let
$A\subseteq B$ be full, possibly empty. Define
\begin{equation}\label{eq:K}
 K=(B\times S_r)\ \cup\ (A\times D_r).
\end{equation}
Both pieces are full in $K$. In fact, a simplex of the second piece
avoiding $c$ belongs to the first, and a simplex of the first projecting
into the vertex set of $A$ belongs to the second. The union is flag.
A clique with a vertex of second coordinate $c$ has all its first
coordinates in $A$, and every other clique lies in the first piece.

Write $W=W_K$ for the right-angled Coxeter group with one involution
for each vertex of $K$ and commutation relations along its edges.
Set
\[
 G=[W,W]=\ker\bigl(W\longrightarrow(\Z/2)^{V(K)}\bigr).
\]
This particular subgroup $G$ is RFRS. Indeed Agol
\cite[proof of Theorem~2.2]{Agol} explicitly allows the kernel of
abelianization as the RFRS subgroup of a finitely generated right-angled
Coxeter group. Also $G$ embeds in the right-angled Artin group on the
same graph by Linnell, Okun and Schick \cite[Proposition~5(2)]{LOS}.

\begin{formula}
Suppose $r>\dim B$. For every field $k$ and every embedding of $kG$ in
a division ring $\D$, one has
\begin{equation}\label{eq:formula}
 \dim_{\D} H_i(G;\D)=[W:G]\,\dim_k\widetilde H_{i-1}(B;k)
 \qquad (i\geq 0).
\end{equation}
Here $\widetilde H_{-1}(B;k)=0$ since $B$ is nonempty.
\end{formula}

\subsection{Chains for full subcomplexes}

Use the cubical Davis complex $X$ of $W$ \cite[Chapters~7 and~12]{Davis}.
Its vertices are the elements of $W$, and the cubes have vertex sets
$wW_\sigma$ for simplices $\sigma$ of $K$, including the empty simplex.
Here $W_\sigma$ is generated by the vertices of $\sigma$. The presentation
gives simple connectivity, since involution relations are backtracks
and commutations are realized by squares. All vertex links are $K$,
so the cubical link condition makes $X$ CAT(0), hence contractible.
The left action of $G$ is free and cocompact. Indeed, cube stabilizers
in $W$ are conjugates of the groups $W_\sigma$, on which abelianization
is injective.

Fix $k$ and $\D$ as in Theorem~B. For a full subcomplex $J\subseteq K$,
let $X[J]$ contain all the vertices of $X$ and the cubes with directions
in $J$. Work with the complexes of left $\D$-vector spaces
\[
 C(J)=\D\otimes_{kG} C_*(X[J];k).
\]
We use cellular chains with left $G$-action and right multiplication
on $\D$ for the tensor product. Thus $H_*C(K)=H_*(G;\D)$.
Even when $J$ has no vertices, $C(J)$ has a degree-zero term
\begin{equation}\label{eq:empty}
 E=\D\otimes_{kG} k[W]\cong\D^{[W:G]} .
\end{equation}
It is the only term of $C(\varnothing)$.

\begin{lem}\label{lem:operations}
Let $J$ be full in $K$.
\begin{enumerate}
\item If $J$ has a discrete pair as a join factor, $C(J)$ is acyclic.
\item If $J$ is a cone on $L$ and $C(L)$ is acyclic, then $C(J)$ is acyclic.
\item If $v$ is a vertex of $J$ and $C(\lk_J v)$ is acyclic, then
$C(J-v)\to C(J)$ induces an isomorphism in homology.
\end{enumerate}
\end{lem}

\begin{proof}
The special subgroup $W_J$ embeds by the retraction that kills the
generators outside $J$. The components of $X[J]$ are translates
$wX_J$ of its Davis complex, with vertex sets $wW_J$. The stabilizer
of this component in $G$ is
\[
 H_w=G\cap wW_Jw^{-1}=w[W_J,W_J]w^{-1},
\]
using the inclusion on abelianizations. Grouping components by
$G$-orbits and inducing their cellular chains gives
\begin{equation}\label{eq:orbits}
 C(J)\cong\bigoplus_{w\in G\backslash W/W_J}
       \D\otimes_{kH_w}C_*(wX_J;k),
\end{equation}
with one representative for each double coset.

For (1), a discrete pair $\{s,t\}$ gives an infinite dihedral direct
factor of $W_J$. Thus $z=w(st)^2w^{-1}$ is a nonidentity central
element of $H_w$. On the cellular resolution of the trivial
$kH_w$-module, the action of $z$ is an equivariant chain map lifting
the identity. By comparison of free resolutions, $z-1$ is equivariantly
chain homotopic to zero. After tensoring, it acts by right multiplication
by $z-1$ on the coefficient factor. This is invertible since $kG$
embeds in $\D$, and the inverse also commutes with $H_w$. Each summand
in \eqref{eq:orbits} is therefore acyclic.

For (2), the new factor of $W_J$ is of order two and the corresponding
factor of $X_J$ is an interval. The stabilizer $H_w$ acts trivially on
this interval and is also the stabilizer of $wX_L$. Collapsing to
this end gives a chain homotopy equivalence to a summand for $L$,
which is acyclic by assumption.

For (3) use the vertex removal argument of
\cite[Lemma~3.2]{AOS3}. The link, closed star and deletion are full
by flagness. There is a short exact sequence
\[
 0\longrightarrow C(\lk_J v)
  \longrightarrow C(J-v)\oplus C(\st_J v)
  \longrightarrow C(J)\longrightarrow 0.
\]
Indeed it is split in each cellular degree before tensoring, by the
basis of cube orbits. The star is a cone on the link, so (2) and the
homology sequence give the claim.
\end{proof}

\subsection{Counting pairs in links}

A block is a singleton or a discrete pair. In a join $Q$ of blocks we
order all vertices of each block before those of the next. Singletons
are useful because they appear in links even if one starts with pairs
alone.

\begin{lem}\label{lem:block}
Suppose a full subcomplex $J$ of $K$ is isomorphic to the staircase
product $\Delta^a\times Q$, where $Q$ is a join of blocks with $s$
pair blocks. If $s>a$, then $C(J)$ is acyclic.
\end{lem}

\begin{proof}
Induct on $a$. When $a=0$ there is a pair factor, so
Lemma~\ref{lem:operations}(1) applies. For $a>0$ number the vertices of
$\Delta^a$ from $0$ to $a$. Delete the vertices $(a,v)$ of the last
layer in increasing block order, breaking ties arbitrarily.

At the time $(a,v)$ is deleted, let $Q_{<}$ and $Q_{>}$ be the joins of
the blocks strictly before and strictly after the block of $v$. Its
current link is
\begin{equation}\label{eq:link}
 Q_{>} * \bigl(\Delta^{a-1}\times (Q_{<}*\{v\})\bigr),
\end{equation}
where an empty list of blocks contributes no join factor. Indeed, within
the last layer the remaining neighbors are the vertices of later blocks.
The other member of a pair containing $v$ is never a neighbor. In the
lower layers, comparability with $(a,v)$ requires the second coordinate
to be at most $v$, and the simplex condition excludes its partner.
Every lower neighbor is adjacent to every upper neighbor. Flagness
now gives \eqref{eq:link}.

If $Q_{>}$ has a pair, the link gives an acyclic chain complex by
Lemma~\ref{lem:operations}(1). Otherwise $Q_{<}*\{v\}$ has at least
$s-1>a-1$ pairs. Apply induction to the product in parentheses and
then take a cone for each remaining singleton of $Q_{>}$.
All the complexes used here are full, since each deletion is full,
links of vertices in flag complexes are full, and so are join factors.
Thus Lemma~\ref{lem:operations}(3) applies at each step. The remaining
$\Delta^{a-1}\times Q$ has acyclic chains by induction.
\end{proof}

\subsection{Gluing over the base}

\begin{proof}[Proof of Theorem~B]
We use the Mayer--Vietoris argument of Davis and Leary
\cite[\S10.1]{DL} for Salvetti complexes. In its application to
homology growth \cite[proof of Theorem~1]{AOS1}, positive-dimensional
intersections of tori contribute sublinearly along a residual chain.
Here Lemma~\ref{lem:block} makes the corresponding terms vanish
exactly over $\D$.

Cover $K$ by the following full subcomplexes, indexed by a finite set $I$:
\[
 \sigma\times S_r \quad(\sigma\text{ maximal in } B),
 \qquad
 \tau\times D_r \quad(\tau\text{ maximal in } A).
\]
Use only nonempty simplices. Write $J_U$ for the intersection indexed
by $\varnothing\ne U\subseteq I$. Every nonempty $J_U$ is the product
of a simplex of dimension at most $\dim B$ with $S_r$ or $D_r$.
Both second factors have $r$ pairs, so Lemma~\ref{lem:block} gives
$H_*C(J_U)=0$ for these intersections. The nerve $N$ of the cover is
also the nerve of the corresponding indexed cover of $B$ by the base
simplices, since all the second factors contain $S_r$. Nonempty
intersections in the base are simplices, so the nerve lemma gives
$N\simeq B$.

Fix an order on $I$ and take the finite double complex
\[
 T_{p,q}=\bigoplus_{\substack{U\subseteq I\\ |U|=p+1}}
                  C_q(J_U),\qquad p,q\geq 0,
\]
with cellular and alternating inclusion differentials, using the
usual sign in the total differential. It is important here to include
\emph{all} nonempty index sets $U$, even when $J_U$ is empty.
Augment each horizontal row to $C_q(K)$. The resulting rows are exact.
Indeed, for any orbit of $q$-cubes, its copies form the augmented
simplicial chains with coefficients in $\D$ of the simplex on those
cover members containing the directions of the cube. This simplex is
nonempty, and for a vertex its index set is all of $I$. This verifies
exactness directly after tensoring. Hence the total homology is
$H_*C(K)$.

Taking cellular homology first instead, only the terms with empty
$J_U$ survive, each equal to $E$ in degree zero by \eqref{eq:empty}.
Between such terms all inclusions act by the identity on $E$.
Thus the surviving row is exactly
\[
 E\otimes_k C_*(\Delta_I,N;k),
\]
where $\Delta_I$ denotes the full simplex on $I$ and $E$ carries its
right $k$-action from $k[W]$. Indeed there is one summand for each face
outside $N$, and boundary faces in $N$ contribute zero. Since only one
row remains, there are no higher differentials. As $\Delta_I$ is contractible and $N$ is nonempty,
\[
 H_i(G;\D)\cong E\otimes_k H_i(\Delta_I,N;k)
           \cong E\otimes_k \widetilde H_{i-1}(B;k)
\]
as left $\D$-vector spaces. Equation~\eqref{eq:empty} gives the formula.
\end{proof}

\section{The manifold and the obstruction at infinity}\label{sec:ends}

A one-ended locally finite complex $Y$ is \emph{simply connected at
infinity} if for every compact $C\subseteq Y$ there is a compact
$C'\supseteq C$ such that every loop outside $C'$ contracts outside
$C$. For a finitely presented group this can be tested on the universal
cover of any finite connected complex with that fundamental group
\cite[Appendix~G.4]{Davis}.

\begin{prop}\label{prop:ends}
Let $P$ be a closed connected aspherical PL manifold of dimension at least
three. If some finite-index subgroup of $\pi_1P$ maps onto $\Z$ with
finitely presented kernel, then $\pi_1P$ is simply connected at infinity.
\end{prop}
\begin{proof}
Pass to the corresponding connected finite cover $P'$ and write the
extension as
\[
 1\longrightarrow L\longrightarrow\pi_1P'\longrightarrow\Z
   \longrightarrow 1 .
\]
Since $L$ is finitely generated, \cite[Corollary~E]{FIK} gives that
$L$ has one end. In particular it is infinite. Jackson's extension
theorem \cite{Jackson}, as stated in \cite[Theorem~1.3]{CM}, says that in a short
exact sequence of infinite finitely presented groups the middle
group is simply connected at infinity if either outer group is
one-ended. This applies here by finite presentability of $L$.
The universal cover is common to $P$ and $P'$, giving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~A]
Let $B$ be the Poincar\'e homology $3$-sphere with the interior of a
small PL ball removed. It is integrally acyclic by Mayer--Vietoris and
has the nontrivial fundamental group of the homology sphere by van
Kampen. Take a barycentric subdivision of a finite PL triangulation of
$(B,\partial B)$. This makes $B$ flag with $A=\partial B$ full, since
simplices in the subdivision are chains of faces. Choose any vertex
order and form \eqref{eq:K} with $r=4$. Then
\[
 |K|=\partial\bigl(|B|\times |D_4|\bigr).
\]
In particular $K$ triangulates a closed PL $6$-manifold. It is an
integral homology sphere by Poincar\'e--Lefschetz duality for the
acyclic orientable $7$-manifold $|B|\times |D_4|$. The projection
$K\to B$ has a section $b\mapsto(b,p_1^+)$, so $\pi_1K\ne 1$.

Let $W,G,X$ be as in Section~\ref{sec:formula}. Since $4>3$,
Theorem~B applied to $\D_{kG}$ gives \eqref{eq:van} by the universal
coefficient theorem. Also the full subcomplex over a single base
vertex with second coordinate in $S_4$ is a join of four pairs.
The corresponding special subgroup is a product of four infinite
dihedral groups, whose commutator subgroup $\Z^4$ lies in $G$.

We recall how Davis's construction \cite[\S10.5]{Davis} realizes $G$.
The finite complex $G\backslash X$ is a PL manifold away from its
vertices. Indeed the normal link of a positive-dimensional cube is
the link of a nonempty simplex of the PL manifold $K$, hence a PL
sphere, allowing the empty sphere. Each vertex has a neighborhood
which is a cone on $K$. By the PL case of
\cite[Theorem~10.3.1 and the discussion following it]{Davis}, $K$
bounds a compact contractible PL $7$-manifold $V$. Excise disjoint
open conical neighborhoods of the vertices and glue in copies of $V$
along the resulting boundaries. The result is a closed connected PL
$7$-manifold $M$. Mapping each copy of $V$ to the cone by a collar
and collapsing the remainder to the tip gives a homotopy equivalence
$M\to G\backslash X$. Indeed each replacement map is a homotopy
equivalence of contractible spaces fixing their common boundary,
and the boundary inclusions are cofibrations. Thus $M$ is aspherical
with fundamental group $G$.

To see orientability, cut the cubes along their midplanes. The chambers
before replacement are cones on the subdivided link, one per element
of $W/G$. Adjacent chambers are glued by the identity on matching
panels in their common model. Orient the chambers off their tips by
alternating the orientation according to the sum of the coordinates
in $(\Z/2)^{V(K)}$. Crossing a panel changes that parity, so these
orientations agree on the glued manifold. Orient each cap to match.
We choose a smoothing of $M$, which exists by
\cite[Theorem~3.5(2)]{FNOP}.

To see the obstruction at infinity, recall that $K$ is a closed PL
manifold of dimension at least three. For such nerves, Davis
\cite[Example~9.2.7 and Remark~10.5.2]{Davis} computes the fundamental
groups of a cofinal sequence of neighborhoods of infinity in $X$ as
\[
 \pi_1 K \ \longleftarrow\ \pi_1 K * \pi_1 K
       \ \longleftarrow\ \pi_1 K * \pi_1 K * \pi_1 K
       \ \longleftarrow\ \cdots .
\]
Each map kills the last factor and fixes the others. Loops
representing a nontrivial element of the first factor therefore persist
arbitrarily far out. Thus $X$ is not simply connected at infinity.
Since $X$ is the universal cover of the finite complex $G\backslash X$,
$G$ has the same obstruction. The claim on kernels
now follows from Proposition~\ref{prop:ends}.

A manifold bundle over the circle on a connected finite cover of $M$ would
induce a map on fundamental groups with finite-index image in $\Z$
and kernel the fundamental group of a compact fiber component. This
follows from the homotopy exact sequence, since the fiber has finitely
many components and $\pi_2(S^1)=0$. The kernel would be finitely
presented, a contradiction after identifying the image with $\Z$.
\end{proof}

\begin{rem}
Taking $r=n-3$ with the same $B$ gives closed orientable aspherical
PL examples in every dimension $n\geq 7$. Here $r>\dim B$ and $K$ is again a
nonsimply connected homology sphere. The PL construction and
Proposition~\ref{prop:ends} apply in all these dimensions.
\end{rem}

\end{document}